\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
 pdfauthor={Huimin Zheng},
 pdftitle={Divisibility by powers of two in K2 of Boyd's elliptic curves},
 pdfsubject={Arithmetic of elliptic curves and integral tame kernels},
 pdfkeywords={Boyd, Mahler measure, elliptic curves, K2, tame symbols, 2-adic regulator, isogenies}]{hyperref}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\R}{\mathbf R}
\newcommand{\eps}{\varepsilon}
\newcommand{\tf}{\mathrm{tf}}
\newcommand{\tor}{\mathrm{tors}}
\newcommand{\KT}{K_2^T}
\newcommand{\Ki}[1]{K_2^T(#1)_{\mathrm{int}}}
\newcommand{\cc}[2]{\{#1,#2\}}
\newcommand{\br}[1]{\overline{#1}}
\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Div}{Div}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\res}{res}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{\bfseries Divisibility by powers of two in \(K_2\)\\ of Boyd's elliptic curves}
\author{Huimin Zheng}
\date{31 December 2026\\[2pt]\small\textsc{Preprint for independent review}}
\begin{document}
\maketitle
\begin{abstract}
For each integer $k\geq 6$ we determine the largest power of two dividing the coordinate symbol on $x+x^{-1}+y+y^{-1}=-k$, modulo torsion. In the horizontal tame kernel and in integral Galois cohomology the exponent is the sum of two indicators. The first records whether $k-4$ or $k+4$ is a square. The second records whether $k=8$ or $k+4$ is a fourth power. Imposing the vertical tame conditions changes the answer to two at $k=8$, one at $k=4^s-4$ for integers $s\geq 2$, and zero otherwise. We also determine the horizontal and cohomological exponents of the symbol of Dummigan, Golyshev, de Jeu and Kerr on the two-isogenous curve. The proofs use explicit divisions of symbols, a boundary correction at a corner of the curve, and pairs of local evaluations that detect obstructions even after changing representatives by torsion.
\end{abstract}

\section{Three divisibility questions}

The Laurent polynomial in Boyd's family \cite{Boyd} gives an elliptic curve
and a distinguished pair of functions. Write
\[
 E=E_k:\quad x+x^{-1}+y+y^{-1}=-k,\qquad \xi=\cc{x}{y},
 \qquad k\in\Z,\quad k\ge6 ,
\]
where we take the smooth projective model over \(\Q\).
The symbol occurs in the regulator interpretation of the logarithmic
Mahler measure of \(k+x+x^{-1}+y+y^{-1}\). We ask how much of a
power of two one can remove from this particular symbol while retaining
its arithmetic properties.

For an abelian group \(A\), write \(A_{\tf}=A/A_{\tor}\) and put
\[
 d_A(a)=\sup\{n\ge0:[a]\in 2^n A_{\tf}\}.
\]
For a smooth projective curve \(D/\Q\) use \(\KT(D)\) for the kernel
of all tame symbols at its closed points in \(K_2(\Q(D))\).
The subgroup \(\Ki{D}\) imposes the tame conditions at the vertical
prime divisors of a regular proper flat model over \(\Z\) as well.
It is independent of the model \cite[Prop.~4.1]{LdJ}. We take the
image in the function field throughout. For an elliptic curve \(D\), put
\(M(D)=H^1(\Q,T_2D(1))\).
We use the integral edge class \(z_\eta\in M(D)\) of a horizontal
symbol \(\eta\), with conventions given in Section~\ref{sec:edge}.

\paragraph{Authorship and verification.}
OpenAI Codex and its subagents developed the arguments, drafted the
text and code, and carried out internal checks. No part of the proof
has been checked and understood by a human. There has been no external
peer review or formal verification. The
\href{https://github.com/huiminZheng-collab/boyd-k2-divisibility}{companion repository}
contains reproducible checks of selected calculations.

\clearpage
\begin{theorem}\label{thm:main}
Let \(I_1(k)\) be one if either \(k-4\) or \(k+4\) is a square and
zero otherwise. Let \(I_2(k)\) be one if \(k=8\) or \(k+4\) is a
fourth power and zero otherwise.
\begin{enumerate}
\item[(A)] On the original curve,
\[
 d(k):=d_{\KT(E)}(\xi)=d_{M(E)}(z_\xi)=I_1(k)+I_2(k).
\]
\item[(B)] The symbol \(\xi\) belongs to \(\Ki E\), and
\[
 j(k):=d_{\Ki E}(\xi)=
 \begin{cases}
  2 & k=8,\\
  1 & k=4^s-4,\quad s\in\Z,\ s\ge2,\\
  0 & \text{otherwise}.
 \end{cases}
\]
\item[(C)] Put \(u=k/4\), and on \(E'_u:Y^2=X(X+1)(X+u^2)\)
take the symbol \(\alpha_u\) of \cite[Prop.~10.2]{DGJK} as specified
in \eqref{eq:alpha}. Then
\[
 e(k):=d_{\KT(E'_u)}(\alpha_u)=d_{M(E'_u)}(z_{\alpha_u})=
 \begin{cases}2&k=8,\\ \min(1,d(k))&k\ne8.\end{cases}
\]
\end{enumerate}
\end{theorem}

In particular the original class survives in rational \(2\)-adic
cohomology for every \(k\) in this range. The three exponents can
all differ. For example \(6557=3^8-4\) gives \((d,j,e)=(2,0,1)\).
The theorem concerns divisibility of specified classes. It leaves open
the comparison between the real regulator and an \(L\)-value.

\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
\(k\)&\(d\) (horizontal)&\(j\) (integral)&\(e\) (isogenous)\\
\midrule
\(7,9,112\)&0&0&0\\
\(8\)&2&2&2\\
\(20,29\)&1&0&1\\
\(60\)&1&1&1\\
\(12,252\)&2&1&1\\
\(77,6557\)&2&0&1\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Relation to previous work.}
Dummigan, Golyshev, de Jeu and Kerr \cite[Secs.~9--11]{DGJK} study
the isogenous curve, construct \(\alpha_u\), and distinguish
divisibility of \(2\alpha_u\) on a model from horizontal divisibility.
Their Theorem~10.7 requires each of \(1-u,1+u,1-u^2\) to have odd
valuation at some odd prime. When \(k+4\) is a square, \(1+u\)
is a rational square. When \(k-4\) is a square, \(1-u\) is a negative
square. In either case one of these tests is unavailable.
Part (C) concerns \(\alpha_u\) itself in the two stated groups.
The mod-two criterion for \(z_\xi\) appears in \cite[Sec.~3.1]{Zheng}.
We give the argument here so that none of the additional hypotheses on
special values in that paper are needed.

\paragraph{Proof strategy.}
The sign at a corner can change a compact class even when it disappears
on a punctured curve. Keeping this sign gives the second division test.
On the fourth-power branch we find two local points at which \(xy\)
has the same square class but a quarter of the symbol has opposite
Hilbert symbols. This also detects its image under the isogeny.
The exceptional parameter \(8\) admits a comparison on a quotient
using parallel lines. For the integral problem we change the local
field and detect a sign in its residue group using the full
\(2\)-part of the order of that group.

\section{The integral edge and a sign correction}\label{sec:edge}
We write \(K_2\) additively and identify the second \(K\)-group of a
field with its Milnor group. For \(i=\ord f,\ j=\ord g\) we use
\(\partial\cc f g=(-1)^{ij}\br{f^j/g^i}\).
Write \(\chi_a\) for the additive quadratic character of \(a\in\Q^\times\)
and \(\kappa_2\) for the Kummer map on rational points of an elliptic curve.

\subsection{Compact and open classes}
Let \(D/\Q\) be an elliptic curve and \(U=D-S\) the complement of
a finite Galois-stable set containing the origin. Use continuous
Galois cohomology, and let \(T_U=H^1_{\et}(\br U,\Z_2(2))\).
Geometric localization gives
\begin{equation}\label{eq:loc}
 0\longrightarrow T_2D(1)\longrightarrow T_U
    \xrightarrow{\res}\Div^0_S\otimes\Z_2(1)\longrightarrow0 ,
\end{equation}
where the divisors use geometric points. The same sequence holds modulo
\(N=2^n\). Indeed geometric Kummer theory, before the outer twist,
describes the middle term modulo \(N\) by functions modulo powers,
with orders divisible by \(N\) on \(U\). The boundary consists of the
orders on \(S\) modulo \(N\). A degree-zero vector can be lifted by
dividing its divisor class by \(N\) in the geometric Jacobian.
This also gives the kernel \(D[N]\).

For a sum of symbols of units on \(U\), take the sum of the Kummer cups in
\(H^2_{\et}(U,\mu_N^{\otimes2})\). The Hochschild--Serre edge goes to
\(H^1(\Q,T_U/NT_U)\) since the geometric affine curve has zero
cohomology in degree two. Its kernel is the image of the base field.
Indeed the term of bidegree \((1,1)\) has no incoming differential,
and the remaining filtration step is the image from \((2,0)\).
This does not require cohomological dimension two at the real place.
The edges are compatible in \(n\) and give a class in \(H^1(\Q,T_U)\).
For inverse systems of finite modules we may pass to the limit in
\(H^1\) by compactness. Representatives of each fixed class form a
finite nonempty set, since they differ by coboundaries. Apply the
same argument to preimages of coboundaries for injectivity.

With the constant slot first, the residue of the edge at \(s\in S\)
is the Kummer class over \(\Q(s)\) of the tame symbol. To check this,
restrict to the local Laurent series field at \(s\). At level \(N\)
every principal unit is an \(N\)-th power. A constant paired with
a uniformizer gives its Kummer class by the inertia edge, and the
uniformizer paired with itself contributes the class of \(-1\).
The latter identity and the Steinberg relation also hold for cups of
units on a common open set. In the finite \'etale algebra \(z^N=f\)
the norms of \(z,1-z\) are \(-f,1-f\), respectively, so use the
projection formula whenever the indicated norms are units.

Thus vanishing of all horizontal tame symbols gives a lift of the
edge to \(M(D)\), since the degree-zero boundary module is a summand
of the permutation module with twist, split using the origin.
Here one applies Shapiro's lemma on each orbit. The lift is unique
because the twisted permutation module has no integral invariants,
even after a finite extension splitting the points. Shrinking \(U\) respects
this construction. By Matsumoto's theorem any required equality of
field symbols uses finitely many relations, which one can impose on
a common smaller open set. We obtain a homomorphism
\[
                \KT(D)\longrightarrow M(D),\qquad \eta\longmapsto z_\eta.
\]
It commutes with pullback along finite maps. For comparison with
\cite[(9.2)--(9.4)]{DGJK}, lift the symbol to Quillen \(K_2(D)\)
by localization. On some smaller open set it agrees in Quillen
\(K_2\) with the sum of products of units, by passage to the
function field. On integral products \(c_{22}\) gives the negative
of the two \(c_{11}\) classes cupped together
\cite[Lemma~2.3 and Theorem~3.2(ii)]{Weibel}. The cofinal levels
\(n\ge2\) suffice. The conventions differ at most by an overall sign
and introduce no power of two.

\begin{lemma}\label{lem:sign}
Suppose that \(\eta=2\delta+\cc a f\) belongs to \(\KT(D)\),
with \(a\in\Q^\times\), \(\divi f=2D_0\).
Suppose moreover that at every geometric point \(s\)
\[
             \partial_s\delta=a^{-D_0(s)}(-1)^{D_1(s)}
\]
for rational degree-zero divisors \(D_0,D_1\), where parentheses
denote coefficients. Then, in \(H^1(\Q,D[2])\),
\[
 \br{z_\eta}=\chi_a [D_0]+\kappa_2([D_1]).
\]
\end{lemma}
\begin{proof}
Enlarge \(S\) to include all supports. Let \(K_g(a)\) be a \(2\)-adic
Kummer cocycle, \(e\) a generator of \(\Z_2(1)\),
\(d=D_1\otimes e\), and \(L_f\) the geometric Kummer class of \(f\).
Since \((ge-e)/2\) represents \(-1\), a representative \(b_g\)
of the open edge of \(\delta\) can be chosen with
\(\res b_g=-D_0 K_g(a)+(gd-d)/2\).
Indeed the two sides already agree in cohomology, and a coboundary
adjustment lifts along \eqref{eq:loc}. For any lift \(\tilde d\) of \(d\),
\[
                2b_g+K_g(a)L_f-(g\tilde d-\tilde d)
\]
takes values in the compact module and represents \(z_\eta\).
Reduce this representative modulo two. The half-divisor of \(f\)
gives \([D_0]\). For the last term choose a geometric divisor \(B\)
and a function with divisor \(D_1-2B\). Its class modulo squares lifts
the required boundary. The quotient of a Galois conjugate by the
function has half-divisor \(B-gB\), giving the claimed connecting
class. Signs of classes modulo two are immaterial.
\end{proof}

\subsection{The first division}
Use the model
\[
 V^2=X(X^2+(k^2-8)X+16),\quad X=-4xy,\quad V=4(x-y)(1+xy).
\]
These formulas give a birational map since \((1+xy)(x+y)=-kxy\).
Write \(O\) for the origin, \(P=(0,0)\), \(R=(4,4k)\).
The tangent \(V=kX\) gives \(2R=P\). Set
\[
 t=-x,\quad w=-y,\quad p=tw,\quad
 \theta=\cc{-1}{-4p},\qquad \sigma=\cc t w=\xi-\theta .
\]
The last equality follows by bilinearity, since \(\cc{-1}4=0\).

Both \(\xi\) and \(\sigma\) belong to \(\Ki E\). Indeed at any relevant
discrete valuation \(k\) has nonnegative order. If either coordinate
is a nonunit, the two orders have the same absolute value \(b>0\)
by the equation of \(E\). Invert either coordinate as needed to make
both orders positive, which at most negates the symbol. The ratio of
the resulting coordinates reduces to \(-1\). The tame symbol is
\((-1)^{b^2+b}=1\). In particular \(\theta\) is integral as well.

Set \(\Delta=k^2-16\). It is positive and nonsquare for \(k\ge6\),
as is seen by factoring the difference of squares.
The other two nonzero two-torsion points are exchanged by \(\chi_\Delta\).
Thus the exact sequence
\begin{equation}\label{eq:pi}
  0\longrightarrow \F_2P\longrightarrow E[2]\xrightarrow{\pi}\F_2
             \longrightarrow 0
\end{equation}
gives \(\chi_sP=0\) in \(H^1(\Q,E[2])\) exactly for the square
classes \(1,\Delta\). Also
\begin{equation}\label{eq:kappa}
 \kappa_2(R)=\chi_{k(k+4\eps)}P,\qquad \eps=\pm1 .
\end{equation}
Indeed the line \(V=(k+2\eps)X-8\eps\) meets the cubic in \(R\) and
two points with abscissas satisfying
\(X^2-(8+4\eps k)X+16=0\). They differ by \(P\), by the formula
\((X,V)\mapsto(16/X,-16V/X^2)\), and hence both double to \(R\).
The discriminant is \(16k(k+4\eps)\).

Here is the compact calculation of \cite[Sec.~3.1]{Zheng}. Put
\(z=-xy,\ a=1+x/y,\ c=\cc a x\). From \(1-a=x^2/z\) and
\((1-z)a=-kx\), the Steinberg relations give
\[
 \xi=\cc x z=2c-\cc{-k}z,\qquad \sigma=2c-\cc k z .
\]
The four corners give the following table, with the leading terms
written as functions of \(x\).
\[
\begin{array}{c|rrrr}
 &P&-R&R&O\\ \hline
 (\ord x,\ord y)&(1,1)&(1,-1)&(-1,1)&(-1,-1)\\
 a\text{ to leading order}&-kx&1&-x^2&k/x\\
 \partial c&k&1&-1&-1/k
\end{array}
\]
There are no other contributions since \(x+y\) has no zero on the
torus. Apply Lemma~\ref{lem:sign} to \(\sigma\) with constant \(1/k\),
\(D_0=[P]-[O]\) and \(D_1=[R]-[O]\).
For \(\theta\) take \(\delta=0,\ f=-4p,\ D_1=D_0\). As \(P=2R\),
\[
 \br{z_\sigma}=\chi_kP+\kappa_2(R)=\chi_{k+4}P,\qquad
 \br{z_\theta}=\chi_{-1}P,\qquad \br{z_\xi}=\chi_{-(k+4)}P.
\]
The torsion of \(M(E)\) is exactly \(\langle z_\theta\rangle\).
Indeed it comes from \(H^0(\Q,E[2^\infty](1))\), by tensoring the
Tate module with \(\Q_2\) and taking the quotient. The only nonzero
rational two-torsion is \(P\). All halves of \(P\) are real
(their abscissas are \(4,-4\)), so complex conjugation after twisting
excludes invariant points of order four. The computed reduction of
\(z_\theta\) is nonzero. Finally \(M(E)/2M(E)\) injects into
\(H^1(\Q,E[2])\). The positivity of \(k+4,\Delta\) now shows that
\(z_\xi\) is divisible by two modulo torsion exactly when \(I_1(k)=1\).

\section{Halves, quarters and the fourth-power branch}\label{sec:div}

Assume \(I_1(k)=1\) and write \(k=h^2-4\eps\), with \(h>0\) integral
and \(\eps=\pm1\). The choice is unique since the only positive squares
differing by eight are \(1,9\), corresponding to \(k=5\).
Use
\[
 \begin{gathered}
 A=1+\eps t,\qquad B=1+\eps w,\qquad C=A/h,\qquad D=B/h,\\
 L=1+p,\qquad J=1-p,\qquad G=-\eps p,\qquad S=ABL/J^2 .
 \end{gathered}
\]
The identities behind both divisions are
\begin{equation}\label{eq:two}
 (t+w)L=kp,\qquad C^2/t+D^2/w=1,\qquad S+G(h/J)^2=1.
\end{equation}

\begin{prop}\label{prop:half}
The horizontal symbol
\[
 \beta=\cc C w+\cc t D-2\cc C D+\cc\eps L
\]
satisfies \(2\beta=\sigma\) and
\begin{equation}\label{eq:beta}
 \br{z_\beta}=\chi_hP+\mathbf1_{\eps=-1}\chi_kP .
\end{equation}
\end{prop}
\begin{proof}
Expand the Steinberg symbol of the middle equation in \eqref{eq:two}.
The last term of \(\beta\) is killed by two. To see why we include it,
here are the four tame contributions in order.
\[
\begin{array}{c|rrrr}
 &\cc C w&\cc t D&-2\cc C D&\cc\eps L\\ \hline
 P&1/h&h&1&1\\
 -R&h&h/\eps&h^{-2}&\eps\\
 R&\eps/h&1/h&h^2&\eps\\
 O&h/\eps&\eps/h&1&1\\
 A=0&1/w&1&D^2&1\\
 B=0&1&t&C^{-2}&1
\end{array}
\]
At the two mixed corners \(p\to-1\) and \(L\) has a simple zero.
At the other corners \(t/w\to-1\). On the torus \(L\) never vanishes,
and \(A,B\) have simple disjoint zero sets by \(k\ge6\).
The middle equation in \eqref{eq:two} makes the last two products one.

To compute the compact reduction, write
\begin{align}
 \beta&=\cc h p+2\delta,\label{eq:delta}\\
 \delta&=\cc J G-\cc S{h/J}-\cc B G-\cc h w-\cc C D.\nonumber
\end{align}
Indeed \(\cc A w=\cc A G\), \(\cc B t=\cc B G\) and
\(\cc L G=\cc\eps L\), by Steinberg and the fact that
\(\eps^2=1\). The last identity of \eqref{eq:two} gives
\(\cc{ABL}G=2\cc J G-2\cc S{h/J}\).
The full residue row of \(\delta\) is
\[
\begin{array}{c|rrrrrrr}
 &P&O&-R&R&A=0&B=0&J=0\\ \hline
 \partial\delta&1/h&\eps h&\eps&1&1&1&-1 .
\end{array}
\]
For clarity, at the mixed corners \(J\to2,\ S\to-\eps k/4\).
The last three terms contribute \(\eps,h,1/h\) at \(-R\), and
\(1,1/h,h\) at \(R\). At \(P\) only the fourth term contributes.
At \(A=0\) one has \(J=B\), and at \(B=0\) one has \(J=A,G=t\).
The two points with \(J=0\) are simple, since \(t+w=k/2\) and
\(tw=1\) there. The first two terms contribute \(-\eps\) and
\(ABL/h^2=\eps\). The value at \(O\) also follows by reciprocity.
These supports exhaust all possibilities.

Write \(J_0\) for the zero divisor of \(J\). Apply Lemma~\ref{lem:sign}
with \(D_0=[P]-[O]\) and
\[
 D_1=J_0-2[O]+\mathbf1_{\eps=-1}([-R]-[O]).
\]
The first two terms form \(\divi J\), while the remaining contribution
is computed by \eqref{eq:kappa} with \(k+4\eps=h^2\).
This proves \eqref{eq:beta}. For \(k=8\) the two terms in
\eqref{eq:beta} cancel. Discarding the mixed corner would give
the nonzero class \(\chi_2P\).
\end{proof}

\subsection{Which halves can be halved?}
Since the characters in \eqref{eq:beta} come from positive numbers,
their sum times \(P\) cannot be \(\chi_{-1}P\). Thus \(z_\beta\) is
divisible by two modulo torsion if and only if \(s\) or
\(s(h^2-8\eps)\) is a square, where \(s=h\) for \(\eps=1\) and
\(s=hk\) for \(\eps=-1\). We used \(\Delta=h^2(h^2-8\eps)\).

For \(\eps=1\) we have \(h\ge4\). If \(h\) is odd the factors
\(h,h^2-8\) are coprime, and \(h^2-8\) cannot be a square.
For \(v_2(h)=1,2\) the product has valuation \(3,5\), respectively.
If \(8\mid h\), the odd number \((h^2-8)/8\) is \(7\bmod8\) and
coprime to the odd part of \(h\). This leaves just \(h\) square.

For \(\eps=-1\) the odd parts of \(h,h^2+4,h^2+8\) are pairwise
coprime. Their full product cannot be a square. For odd \(h\) the
second factor is \(5\bmod8\). For \(4\mid h\) its odd part is
\((h/2)^2+1\), strictly between consecutive squares. For \(h=2u\)
with \(u\) odd, the third factor has odd part \(u^2+2\equiv3\bmod8\).

It remains to solve \(Y^2=h^3+4h\) with \(h\ge2\).
If \(h\ne2\), set \(a=h+4/h,\ b=Y(1-4/h^2)\). Then
\(b^2=a^3-16a\ne0\), so the three lengths
\[
 (a^2-16)/|b|,\qquad 8a/|b|,\qquad (a^2+16)/|b|
\]
give a rational right triangle of area four. For completeness, clear
denominators and choose a primitive integral right triangle of nonzero
square area with least hypotenuse. The legs are \(2mn,m^2-n^2\)
with \(m,n\) coprime of opposite parity. The four factors of the area
\(mn(m+n)(m-n)\) are pairwise coprime, so
\(m=r^2,n=s^2,m+n=a_1^2,m-n=b_1^2\).
Now \(u_1=(a_1+b_1)/2,\ v_1=(a_1-b_1)/2\) satisfy
\(u_1^2+v_1^2=r^2\) and \(2u_1v_1=s^2\). This gives a smaller
right triangle of square area \((s/2)^2\), a contradiction. The solution
\(h=2\) gives precisely \(k=8\).

\subsection{A quarter and two local evaluations}
For \(k=r^4-4\) with an integer \(r\ge2\) take \(\eps=1,\ h=r^2\).
The residue row of \(\delta\) shows that
\begin{equation}\label{eq:lambda}
 \lambda=\cc r p+\delta+\cc{-1}J
    \ \in\KT(E),\qquad 2\lambda=\beta,\qquad 4\lambda=\sigma .
\end{equation}
Indeed the first term corrects \(P,O\), and the last corrects both
zeros of \(J\).

\begin{lemma}\label{lem:opposite}
For these parameters \(\pi_*\br{z_\lambda}\ne0\) in \(H^1(\Q,\F_2)\).
\end{lemma}
\begin{proof}
Otherwise \eqref{eq:pi} gives \(\br{z_\lambda}=\chi_aP\) for some
\(a\in\Q^\times\). On the open curve the right side is the edge of
\(\cc a p\) modulo two, since \(\divi p=2[P]-2[O]\).
Hence the cup of \(\lambda-\cc a p\) comes from the base.
At any two points over the same local field with \(p\) in the same
square class, the quadratic Hilbert values of \(\lambda\) must agree.

For even \(r\) take \(t=2,4\) over \(\Q_2\), and set \(w=tv\).
The equation
\[
 (1+t^2v)(1+v)=ktv
\]
has a simple root modulo two, lifting to \(v\equiv-1\bmod8\) because
\(4\mid k\). Thus \(p=t^2v\) is a negative of a square in both cases.
All entries in the symbols are defined and nonzero. The terms with
\(G=-p\) or \(h\) contribute trivially. The element \(S\) is an odd
unit, \(h/J\) has square class \(J\), and \(J\equiv1\bmod4\).
By the Hilbert symbol formula on odd units the value of \(\lambda\)
divided by \((r,-1)_2\) is \((A,B)_2\), respectively
\((3,7)_2=-1\) and \((5,5)_2=1\).

For odd \(r\), \(r^2+2\equiv3\bmod8\). Choose an odd prime
\(q\equiv3\bmod4\) occurring to odd multiplicity in \(r^2+2\).
Then \(a_q=v_q(k)\) is odd, \(q\nmid r\), and \(2\) is nonsquare
modulo \(q\) since \(-2\) is square. Take \(t=q\) and lift both
simple roots \(p\equiv0,-1\bmod q\) of
\[
                  (t^2+p)(1+p)=ktp.
\]
On the first branch \(p=-t^2(1+p)/(1+p-kt)\), so \(-p\) is a square,
\(v_q(w)=1\), and \(A,B,J,L,C,D,S\) are units. Every Hilbert symbol
in \eqref{eq:lambda} is positive. On the second branch \(-p\) is
again square, \(A\equiv1,\ J\equiv2\bmod q\), and
\[
 v_q(B)=-1,\qquad v_q(L)=a_q+1,\qquad v_q(S)=a_q .
\]
Here \(C\) is square, and the only negative symbol is
\((S,h/J)_q\), since \(h/J\) is a nonsquare unit.
These opposite evaluations prove the assertion in both cases.
\end{proof}

The torsion in \(M(E)\) has zero projection modulo two. Hence
\(z_\lambda\) is indivisible by two modulo torsion. For example
\(k=6557\) uses \(r=9,q=83\). Together with the explicit divisions
and the homomorphism of Section~\ref{sec:edge}, this proves (A) except
at \(k=8\).

\section{An integral quarter at eight}\label{sec:eight}

Here the quarter comes from the quotient by simultaneous inversion.
We give an explicit identity of field symbols, including the torsion
term. The use of parallel lines is motivated by Mellit \cite{Mellit}
and Brunault's conductor \(24\) calculation \cite[Appendix B]{AC}.

\subsection{Descent and four Steinberg relations}
Set \(k=8,\ b=-y,\ a=x+x^{-1}\), so \(b+b^{-1}=a+8\). Use the map
\[
 q:E_8\longrightarrow D:\quad Y^2=X(X+4)(X+16),\qquad
 X=\frac{8(a+10)}{a-2},\quad Y=\frac{48(x-x^{-1})(b-b^{-1})}{(a-2)^2}.
\]
Substitution verifies the equation. The invariant functions \(a\)
and \((x-x^{-1})(b-b^{-1})\) recover \(x,b\) up to simultaneous
inversion, so this map has degree two. Put
\[
 U=\frac{6X-Y}{6X+Y}=-1+\frac{12(Y-6X)}{(X-8)^2},\qquad
 F=\frac{-96(X+4)}{(X-8)^2},\quad F_8=\frac{-48(X+16)}{(X-8)^2}.
\]
In this subsection use \(K_2\) modulo the subgroup
\(\cc{-1}{K^\times}\) for the relevant field \(K\).
In this quotient the symbol is alternating and signs in the entries
can be dropped. Suppressing pullbacks, direct substitution gives
\[
 U=(x-b)/(xb-1),\qquad b=(x+U)/(1+Ux),\qquad
 F_8=(4-a^2)/8=(1+x/U)(1+Ux)/x.
\]
Consequently \(\xi=q^*\cc U{F_8}\) in this quotient. Indeed expand
\(\cc x b\), using Steinberg for \(-x/U\) and \(-Ux\) to replace
\(\cc x{1+x/U}\) by \(\cc U{1+x/U}\) and
\(-\cc x{1+Ux}\) by \(\cc U{1+Ux}\).

Let \(A_0=(8,48),\ T=2A_0=(0,0),\ Q=(-4,0),\
R_0=A_0+Q=(-8,16)\) on \(D\). Use the order
\[
 \mathcal G=(O_D,A_0,T,-A_0,Q,R_0,T+Q,-R_0)
\]
on the subgroup \(\Z/4\oplus\Z/2\). Write \([a]\) for a point
divisor and \(d f=\divi f\) in this subsection. Then
\[
 \begin{aligned}
 dU &=2[A_0]-2[-A_0],\\
 dF &=2[Q]+2[O_D]-2[A_0]-2[-A_0],\\
 dF_8 &=2[T+Q]+2[O_D]-2[A_0]-2[-A_0].
 \end{aligned}
\]
Both \(\cc U F\) and \(\cc U{F_8}\) are horizontally closed. At
\(-A_0\) each of \(U,F,F_8\) has leading coefficient \(-1152\) in
the parameter \(X-8\). At \(A_0\) the leading coefficient of \(U\)
is its reciprocal, by \(U(X,-Y)=1/U(X,Y)\). At the other points
in the displayed supports \(U=\pm1\), and the orders of \(F,F_8\)
are even.

Let \(\rho=[-1]\) and \(\tau_g(H)=H+g\). The following table gives
an integral certificate. Its last three columns list line sections
as triples with multiplicities. They give the numerator of \(f\),
the numerator of \(1-f\), and the common denominator, respectively.
For this table only use the indices \(0,\ldots,7\) in the displayed
order on \(\mathcal G\).
\[
\begin{array}{rrlccc}
 c&g& f & N_1 & N_2 & D_0\\ \hline
  1&A_0&8/X &000&013&022\\
 -1&R_0&12/(X+4)&000&013&044\\
  2&Q&-32/(2X-Y)&000&156&277\\
  4&A_0&-2(X+8)/(2X-Y)&057&147&277
\end{array}
\]
For example \(Y=2X\) has intersection polynomial \(X(X+8)^2\).
The last two complementary lines are \(Y=2X+32\) and \(Y=4X+16\),
with intersection polynomials
\((X-8)(X+8)(X+16)\) and \((X-8)(X+8)(X+4)\).
One obtains
\begin{equation}\label{eq:wedge}
 dU\wedge d(F_8/F^4)=
  \sum_{(c,g,f)} c(1-\rho^*)\tau_g^*(df\wedge d(1-f)).
\end{equation}
For an explicit verification subtract the column \(D_0\) from each
of \(N_1,N_2\) as multiplicity vectors. Replace \(v(H)\) by \(v(H+g)\)
before forming \(vw^t-wv^t\), then subtract its simultaneous inversion.
The sum has row \(1\) equal to
\((-12,0,0,24,-16,0,4,0)\).
The other independent rows give zero off rows and columns \(1,3\).
Skew symmetry and anti-invariance determine the rest, giving the
left side.

Here is why the divisor calculation suffices. Let \(L\) be the group
of rational functions supported on \(\mathcal G\) modulo \(\{\pm1\}\)
and \(C_0=\Q^\times/\{\pm1\}\). The quotient \(L/C_0\) embeds in
the divisor group and is free. Lift \eqref{eq:wedge} by omitting
\(d\) and let \(W\) be left side minus right side in \(\bigwedge^2 L\).
It lies in \(C_0\wedge L\). Its tame symbols modulo signs vanish, by
horizontal closure and Steinberg. On
\((C_0\wedge L)/\bigwedge^2 C_0=C_0\otimes(L/C_0)\) these tame maps
are just the injection induced by the divisor map, since \(C_0\) is
free. Thus \(W\in\bigwedge^2 C_0\). Inversion fixes constants but
negates \(W\), since \(\rho^*U=1/U\). This exterior square is torsion
free, so \(W=0\). Mapping to the alternating quotient of \(K_2\)
kills all four Steinberg pairs, as well as their translates and inverses.

Put \(\gamma=\cc U F,\ \gamma^\circ=\cc{-U}F\). Since \(dF\) is even,
both are horizontal and differ by two-torsion. We have proved that
\(\xi-4q^*\gamma^\circ=\cc{-1}{f_0}\) in the field for some \(f_0\).
Horizontal closure forces \(\divi f_0\) to be even. Its half has
rational two-torsion class, hence is principal or differs from
\([P]-[O]\) by a principal divisor. These principal functions can be
taken over \(\Q\) by Riemann--Roch. Thus the difference is
\(\cc{-1}{c_0}+i\theta\) for \(c_0\in\Q^\times,\ i\in\{0,1\}\).
At \(P\) use the leading coefficient map with uniformizer \(x\).
It induces a specialization of \(K_2\), since the two leading coefficients
in a Steinberg pair either include \(1\), form a Steinberg pair, or are
opposites. Here \(y\sim-x\), so \(\xi,\theta\) specialize to zero.
Also \(q(P)=A_0\) and \(UF\to1\), so the leading coefficients of
\(-U,F\) are opposite reciprocals and their symbol vanishes. Hence
\(\cc{-1}{c_0}=0\). Since \(\br{z_\xi}\ne0\), we conclude
\begin{equation}\label{eq:exact8}
                \xi-\theta=4q^*\gamma^\circ=4q^*\gamma .
\end{equation}

\subsection{The compact upper bound}
Write
\[
 L_0=-X/4,\quad c=-24,\quad Z=\frac{2(Y-6X)}{X(X-8)},\quad
 W_0=\frac4{X-8}.
\]
We have \(U=L_0 Z^2,\ F=c(1-L_0)W_0^2\). Hence
\begin{equation}\label{eq:delta8}
 \gamma=2\delta_8-\cc c{L_0},\qquad
 \delta_8=\cc Z F+\cc{L_0}{W_0}.
\end{equation}
The orders and tame symbols are
\[
\begin{array}{c|rrrrr|r}
 &U&F&L_0&Z&W_0&\partial\delta_8\\ \hline
 O_D&0&2&-2&1&2&1/c\\
 T&0&0&2&-1&0&c\\
 Q&0&2&0&0&0&1\\
 A_0&2&-2&0&1&-1&1\\
 -A_0&-2&-2&0&-1&-1&1
\end{array}
\]
Indeed at \(T\) the residue is \(F/W_0^2=-24\), and at \(Q\)
one has \(Z^2=1\). At \(A_0,-A_0\) it is \(1/(UF),F/U\),
respectively, interpreted by limits. The row at infinity follows
by reciprocity. The identity \(Y^2-36X^2=X(X-8)^2\) accounts for
all zeros and poles. Lemma~\ref{lem:sign} gives
\(\br{z_\gamma}=\chi_{-6}T\).
Since
\[
 q^*L_0=-2xb\left(\frac{b+1}{b(x-1)}\right)^2,
\]
the geometric half-divisor pulls back to \(P\), giving
\(\br{q^*z_\gamma}=\chi_{-6}P\). For \(k=8\) the kernel of
\(s\mapsto\chi_sP\) consists of the square classes \(1,3\).
Neither \(-6\) nor \(6\) belongs to this kernel. Thus the quarter
in \eqref{eq:exact8} is indivisible by two modulo torsion already in
\(M(E_8)\). This completes part (A) of Theorem~\ref{thm:main}.

\subsection{Vertical closure of the quarter}\label{sec:v8}
The change from \(U\) to \(-U\) is useful for integrality. Set
\[
 G_0=-U,\qquad H=\frac{(G_0-1)^2}{G_0}=\frac{144X}{(X-8)^2},
 \qquad 1+\frac{F}{H}=\frac{X-8}{3X}.
\]
We check \(\partial\gamma^\circ=1\) at every discrete valuation \(\nu\)
of the function field. Put \(a=\nu X,\ d=\nu(X-8),\ e_i=\nu i\)
for \(i=2,3\). If \(\nu H>0\), \(G_0\) reduces to one. Otherwise
\(4e_2+2e_3+a-2d\le0\), forcing \(a=3e_2\), since for unequal
orders \(d=\min(a,3e_2)\). Thus
\[
 d\ge7e_2/2+e_3,\qquad \nu(1+F/H)=d-e_3-a\ge e_2/2 .
\]
If \(\nu H=-n<0\) the last inequality is strict, \(F/H\) reduces
to \(-1\), and \(\nu G_0=\pm n\). Accordingly either \(FG_0\)
or \(F/G_0\) reduces to \(-1\), and the tame symbol is
\((-1)^{n^2+n}=1\).

If \(\nu H=0\), then \(G_0\) is a unit. For \(e_2>0\), \(F\)
is a unit too. Otherwise \(a=0,\ d=e_3\), and
\(a'=\nu(X+4)\ge d,\ \nu F=a'-d\). If \(a'>d\), then
\(X-8\sim-12,\ \nu(X+16)=d\), and \(H\) reduces to \(-4\).
Thus \(\br G_0=-1\), while \(a'+d\) is even by the cubic equation.
This gives trivial tame symbol in the last case as well. Under a finite
field extension the tame value pulls back to its residue image raised
to the ramification index. Consequently \(q^*\gamma^\circ\) is
integral, proving \(j(8)=2\).

\section{The integral tame kernel}\label{sec:int}

The inclusion of the integral subgroup in the horizontal group remains
injective after quotienting each by its own torsion. Thus \(j(k)\le d(k)\).
If a horizontal half or quarter is known, its class modulo torsion is
unique. To disprove integral divisibility, we must rule out every
integral representative of this class. Testing one representative
at a single vertical divisor need not do this.

\begin{lemma}\label{lem:vertical}
Let \(F/\Q_q\) be finite, \(q\) odd, with residue field \(\kappa\)
of order \(Q\). Suppose there are two embeddings of \(\Q(E)\)
into \(F\) over \(\Q\) at which \(\eta\in\KT(E)\) has tame values
\(1,-1\), respectively. Then its class in \(\KT(E)_{\tf}\)
has no representative in \(\Ki E\).
\end{lemma}
\begin{proof}
An integral representative \(\gamma\) would have tame value one
for both embeddings. Indeed \(\Ki E\) is the image in the field of
Quillen \(K_2\) of the regular proper model, by the proof of
\cite[Prop.~4.1]{LdJ}, see also \cite[Sec.~10]{DGJK}.
In the coniveau sequence the only possible higher differential out
of the tame kernel has target a subquotient of the sum of \(K_1\)'s
of the closed points of the surface. It vanishes because the
\(K_1\) row at codimension two is exhausted by residues from
codimension one, as in the cited proof.
By properness the morphisms from \(\operatorname{Spec}F\) extend
to \(\operatorname{Spec}\mathcal O_F\). Pull back a model lift and
use localization for the discrete valuation ring. This argument also
applies to \(\theta\).

The difference \(z_\gamma-z_\eta\) is torsion, hence equals
\(i z_\theta\) for \(i=0\) or \(1\). Put
\[
                         N=2^{v_2(Q-1)}.
\]
By Section~\ref{sec:edge} the cup of \(\gamma-\eta-i\theta\)
at level \(N\) comes from \(\Q\) on a common affine open.
The embeddings pass through the generic point, so the two pullbacks
to \(H^2(F,\mu_N^{\otimes2})\) agree. Take their residues in
\(H^1(\kappa,\mu_N)=\kappa^\times/(\kappa^\times)^N\).
For a cup of two elements the residue is its tame symbol modulo
\(N\)-th powers, up to a common inversion. Indeed unit Kummer classes
are unramified and a uniformizer gives the tame inertia generator,
with \(\cc\pi\pi=\cc{-1}\pi\) for the repeated slot.
Thus \(1\) and \(-1\) must agree in this quotient, impossible
since \((Q-1)/N\) is odd.
\end{proof}

In our applications \(F\) is the unramified quadratic extension of
\(\Q_q\) followed by adjoining \(\pi^3=q\). Its normalized valuation
\(\nu\) satisfies \(\nu(q)=3\), and \(Q=q^2\). The residue field
contains a square root of \(-1\). For \(q=3\) the lemma uses \(N=8\),
since reduction modulo squares would miss the sign.
We specify convenient centers for the \(t\)-coordinate of two points.
In each calculation a simple residual root of a scaled equation
persists for all \(t\) in a sufficiently small ball, with unchanged
leading data. In that ball choose \(t\) transcendental over \(\Q\).
Since \(t\) is nonconstant on the integral curve, the resulting
point gives an embedding of its function field.

\subsection{A prime dividing the square root}
By part (A) only \(k=h^2-4\eps\) needs consideration. If \(q\mid h\)
is odd put \(H=\nu(h)\ge3\). At the first center take
\(t=-\eps+\pi^{H-1}\) and \(B=A z\), and at the second take
\(t=-\eps+\pi^{H+1}\) and \(B=h z\).
The equation \(A^2/t+B^2/w=h^2\), divided by \(A^2\) and \(h^2\)
respectively, gives the simple residual equations
\[
                 z^2=-1,\qquad z^2=-\eps .
\]
In both cases \(t,w,L\) are units, with \(\br t=\br w=-\eps\).
The orders \((\nu C,\nu D)\) are \((-1,-1)\) and \((1,0)\).
The tame values of \(\beta\) are therefore
\[
       (\br w/\br t)(-\br z)^{-2}=-1,\qquad \br D^2/\br w=1 .
\]
Any integral half modulo torsion would represent \([\beta]\)
horizontally. Lemma~\ref{lem:vertical} rules this out. This works at
every multiplicity of \(q\) in \(h\).

\subsection{Existence of an integral half}
Let \(h=2^s,\ \eps=1\), so \(s\ge2\). We claim \(\beta\) is integral.
In residue characteristic two this follows from \(2\beta=\sigma\)
because the multiplicative group of a field of characteristic two has
no nontrivial element of order two. At any other vertical valuation
\(h\) is a unit and the last symbol of \(\beta\) is zero.
If \(t,w\) are units, \(C,D\) are integral and cannot both have
positive order by \eqref{eq:two}. If \(\nu C>0\) the contribution is
\((\br D^2/\br w)^{\nu C}=1\), and similarly for \(D\).

If one coordinate is a nonunit, both orders have absolute value \(b>0\).
For two zeros the leading values of \(C,D\) are \(1/h\);
for two poles those of \(C/t,D/w\) are \(1/h\), and \(w/t\)
reduces to \(-1\). In these cases the first two tame factors
cancel and the third is one. For a zero of \(t\) and a pole of \(w\)
the product \(tw\) reduces to \(-1\), giving the three factors
\(\br h^b,\br h^b,\br h^{-2b}\). Exchanging \(t,w\) negates the sum
of the first three symbols. Hence \(j(4^s-4)\ge1\).

\subsection{Two branches at primes dividing the parameter}
Suppose \(q\mid k\) is odd and \(q\nmid h\).
For the first point choose a unit \(t\) with \(\br t^2\ne\pm1\)
and lift \(w\equiv-t\) in \((t+w)(1+tw)=ktw\). The root is simple
and all slots of \(\beta\) and, where applicable, \(\lambda\) are
units. At the second center take \(t=1+\pi,\ w=(L-1)/t\). Then
\[
                 L^2+(t^2-1-kt)L+kt=0.
\]
Set \(L=\pi z\) and divide by \(\pi^2\). As \(\nu k\ge3\), the
reduced equation is \(z(z+2)=0\). Lift the root \(-2\). We get
\begin{equation}\label{eq:local}
 \br t=1,\quad \br w=-1,\quad \nu L=\nu(1+w)=1,\quad
 \br J=2,\quad \br{-p}=1 .
\end{equation}
Indeed \(t-1+L\equiv-\pi\bmod\pi^2\).

For \(\eps=-1,\ h=2^s\) the case \(s=1\) is Section~\ref{sec:v8}.
For \(s\ge2\) take any odd \(q\mid 4^{s-1}+1\). At the second
point \(\br h^2=-4,\ \nu C=1,\ \br D=2/\br h\).
The tame value of \(\beta\) is
\(\br w^{-1}\br D^2(-1)=-1\), where the last factor comes from
\(\cc{-1}L\). The lemma excludes an integral half.

Finally take \(\eps=1,\ h=2^s\). For odd \(s\), part (A) bounds the
exponent by one. For even \(s\) use the quarter \eqref{eq:lambda}
and choose an odd \(q\mid h+2=2(2^{s-1}+1)\). Now \(\br h=-2\).
At the second point, \(\br C=-1,\ \nu D=1,\ \nu S=2\).
Since \(h/J\) reduces to \(-1\), its pairing with \(S\) gives
trivial tame value. The terms with \(G=-p\) contribute one by
\eqref{eq:local}. All other factors are units except for the term
\(-\cc C D\), whose tame is \(-1\). Thus \([\lambda]\) has no
integral representative. The use of ramification degree three fixes
\(\nu L=1\) even when \(v_q(k)\) is even, as at \(k=252,\ q=3\).
This proves part (B).

\section{The other end of the isogeny}\label{sec:isog}

Write \(E'=E'_u\) as in the theorem. In the notation of
\cite[Prop.~10.2 and Prop.~11.1]{DGJK} set
\begin{equation}\label{eq:alpha}
 v=\frac{X+u^2}{Y},\quad W=\frac{u(X+1)-Y}{u(X+1)+Y},\quad
 H'=\frac{u(X+1)+Y}{X+u},\quad
 \alpha_u=\cc v W+\cc{-1}{H'} .
\end{equation}
The symbol is horizontal by the cited proposition. The map
\(\phi:E'\to E\) is given by \((t,w)=(-vW,v/W)\).
It has degree two, with \(\phi(O')=P\). Its homomorphism part
\(\phi-P\) has kernel generated by \(Q'=(-u^2,0)\).
Indeed the two zeros of \(v\) are \(O',Q'\) and \(W\) is a unit at both,
while \(p\circ\phi=-v^2\) and \(\divi p=2[P]-2[O]\).
In field symbols
\begin{equation}\label{eq:pull}
               \phi^*\sigma=\cc{-vW}{v/W}=-2\alpha_u .
\end{equation}
The terms involving \(-1\) cancel by \(\cc f f=\cc{-1}f\).
In the two torsion-free cohomology groups,
\[
        \phi^*z_\xi=-2z_{\alpha_u},\qquad
        \phi_*z_{\alpha_u}=-z_\xi ,
\]
since \(\phi_*\phi^*=2\). In particular if \(e_M=d_{M(E')}(z_{\alpha_u})\)
then \(d(k)-1\le e_M\le d(k)\). On geometric two-torsion
\(\phi^*\) factors as \(\pi\) of \eqref{eq:pi} followed by \(1\mapsto Q'\).
This is the dual isogeny on two-torsion since translations act trivially
on \(\Pic^0\). Equivalently the square pullback of \(p\) up to a constant
shows directly that \(P\) is killed.

\subsection{The fourth-power branch}
For \(k=r^4-4\), \eqref{eq:lambda} and \eqref{eq:pull} give
\(\alpha_u=-2\phi^*\lambda\) modulo horizontal torsion.
By Lemma~\ref{lem:opposite}, \(\br{\phi^*z_\lambda}\) is a nonzero
character times \(Q'\), as \(E'[2]\) is constant.
We check that this direction survives the quotient by torsion.

Write \(P'=(0,0)\), \(d'=u^2-1\). This is positive and nonsquare.
The invariants in \(E'[2^\infty](1)\) are exactly \(E'[2]\),
as in \cite[Prop.~10.6(1)]{DGJK}. Indeed the halves of \(P'\)
are real, while the halves of the two other points have abscissas
\(-u^2\pm u\sqrt{d'}\) and \(-1\pm\sqrt{-d'}\), respectively.
An invariant of order four would have rational abscissa and be sent
to its negative by complex conjugation before twisting.

Modulo two the twisted connecting class of a rational two-torsion
point \(T'\) is \(\kappa_2(T')+\chi_{-1}T'\), by applying the
cyclotomic character modulo four to a half. The point \(P'\)
has the rational half \(Z'=(u,u(u+1))\).
For \(Q'\) put \(a=-u^2,\ U_1=iu,\ V_1=i\sqrt{d'}\).
A half is
\[
 (a+U_1V_1,\ U_1V_1(U_1+V_1)).
\]
Changing both signs adds \(Q'\). Changing only \(V_1\) adds \(P'\),
as one checks by the chord formula. The twisted connections of
\(P',Q'\) therefore reduce to \(\chi_{-1}P',\chi_{d'}P'\).
Neither their span nor any coboundary can absorb the nonzero \(Q'\)
component. Thus \(e_M=1\), with the actual horizontal half already given.

\subsection{Horizontal divisions on the remaining branches}
When \(d(k)=0\), the cohomological upper bound suffices.
For \(d(k)=1\), set \(B_1=\cc h v+\phi^*\delta\).
By \eqref{eq:delta},
\(\phi^*\beta=\cc h{-1}+2B_1\).
The divisor of \(v\) is \(\phi^*([P]-[O])\).
As the map is \'etale, the residue row of \(\delta\) shows that
the factors from \(h\) cancel exactly. The remaining signs are
encoded modulo two by the divisor
\[
 \divi(J\circ\phi)+\mathbf1_{\eps=-1}\phi^*([-R]-[O]).
\]
Here \(R\) denotes the original point \((4,4k)\) on \(E\).
We need a function for the second term. Put \(B'=(-1,0)\) and
\[
 f=\frac{Y-u(X+1)}{X+1}\cdot\frac{Y-(u+1)X}{X}.
\]
The two lines have intersection polynomials \((X+1)(X^2-u^2)\)
and \(X(X-u)^2\). Moreover
\(\phi^*[O]=[P']+[B']\) and
\(\phi^*[-R]=[(-u,u-u^2)]+[Z']\), by the poles of \(v\)
and zeros of \(W\). Hence
\[
 \divi f=\phi^*([-R]-[O])+2([Z']-[O']).
\]
It follows that \(B_2=B_1+\cc{-1}{J\circ\phi}+
\mathbf1_{\eps=-1}\cc{-1}f\) is horizontal.
Equations \(2\beta=\sigma\) and \eqref{eq:pull} now yield
\(\alpha_u=-2 B_2\) modulo horizontal torsion.

For \(k=8\) write \(\psi=q\circ\phi\). In the notation of
\eqref{eq:delta8},
\[
 \psi^*L_0=-2s^2,\qquad
 s=v\,\phi^*\!\left(\frac{b+1}{b(x-1)}\right).
\]
Indeed \(xb\) pulls back to \(v^2\). Consequently
\(\divi s=\psi^*([T]-[O_D])\). The table of \(\partial\delta_8\)
shows that \(B_8=\psi^*\delta_8-\cc c s\) is horizontal.
Since \(\psi^*\gamma=2B_8-\cc c{-2}\) and the constant term
is torsion in \(K_2(\Q)\), we find from
\eqref{eq:exact8} and \eqref{eq:pull} that
\(\alpha_2=-4 B_8\) modulo horizontal torsion.
In fact \(\cc{-24}{-2}=\cc3{-2}+3\cc{-2}{-2}\) is killed by two,
since the first term is Steinberg and the second is a multiple
of a repeated symbol.
All lower bounds for the horizontal group carry over to \(M(E')\),
where the upper bounds have already been proved. This proves (C).

\begin{cor}
If \(u>0\) is an integer congruent to \(4\bmod8\), the class of
\(\alpha_u\) is indivisible by two modulo torsion, both horizontally
and in \(M(E'_u)\).
\end{cor}
\begin{proof}
The residues of \(u-1,u+1\) modulo eight are \(3,5\).
Thus neither \(4u-4\) nor \(4u+4\) is square. In fact the first
division criterion and pushforward alone suffice here.
\end{proof}

In particular the bound in \cite[Cor.~10.8]{DGJK} for this congruence
class can be replaced by indivisibility even when every prime divisor
of \(u+1\) is \(1\bmod4\). For instance \(u=28\) has \(u+1=29\).
The distinction matters in conditional predictions for the valuation
of the Mahler measure ratio, as in \cite[Prop.~3.4]{ABLR}. The other
arithmetic hypotheses in such predictions still require separate input.

\section{The character of the quarter in the family}\label{sec:character}

For the three classifications only the nonvanishing in
Lemma~\ref{lem:opposite} was needed. In fact the character there
can be identified without choosing a prime for each parameter.

\begin{prop}
Let \(r\in\Q\), \(k=r^4-4\), and \(rk(r^4-8)\ne0\).
For the class given by \eqref{eq:lambda},
\[
                       \pi_*\br{z_\lambda}=\chi_2 .
\]
\end{prop}
\begin{proof}
Put \(D_*=r^4-8\) and work over
\(\mathcal S=\operatorname{Spec}\Q[r,1/(rkD_*)]\) with \(r\) now
indeterminate. The cubic of Section~\ref{sec:edge} gives a smooth
proper family here since \(\Delta=r^4D_*\).
Remove the four corners and the zeros of \(A,B,J\) for
\(\eps=1,\ h=r^2\). These divisors are disjoint and finite \'etale
over \(\mathcal S\). Indeed the three pairs on the torus have quadratic
discriminants \(h^2k,h^2k,\Delta/4\) by \eqref{eq:two}, and intersection
of any two pairs would require \(t=w=-1\).
All entries of \(\lambda\) are units on the resulting open family.

We explain the specialization of the compact class. With
\(\Lambda=\Z/2^n\), the relative version of \eqref{eq:loc} consists
of finite locally constant sheaves, compatible with base change by
localization, purity and smooth proper base change. Its middle term
is \(R^1 f_*\Lambda(2)\) for the open family \(f\), and the same
localization sequence gives \(R^2 f_*\Lambda(2)=0\) since the degree
map from the punctures is onto. Take the Leray edge of the unit cups.
Its image in the first cohomology of the boundary sheaf vanishes
at the generic point by the residue computation in Section~\ref{sec:div}.
It therefore vanishes on \(\mathcal S\), since the Galois group of
the generic point surjects onto the fundamental group of this normal
connected base. Here first cohomology of a finite locally constant
sheaf is computed by the fundamental group. Pass to continuous
cocycles as in Section~\ref{sec:edge}. The integral boundary module
has no invariants by the cyclotomic twist. The long exact sequence
of continuous cohomology thus gives a unique integral compact lift.
Functoriality of the edges and uniqueness give its specialization
at every stated rational parameter. This avoids assuming uniqueness
of a finite-level lift.

By Kummer theory on the localization of the principal ideal domain
\(\Q[r]\), the projected class is \(\chi_d\), with
\[
 d=a r^e(r^2-2)^f(r^2+2)^g D_*^i,\qquad a\in\Q^\times,\quad
                   e,f,g,i\in\{0,1\}.
\]
Indeed the positive root of \(D_*\) generates \(\Q(2^{1/4})\), of
degree four. The extension in \eqref{eq:pi} has character
\(\chi_{D_*}\). The connecting map on \(\chi_d\) is cup product
with this character, as is seen by lifting the generator of the
quotient to either of the other two-torsion points. Since a lift
exists, the quaternion class \((D_*,d)\) over \(\Q(r)\) is zero.

At \(r,r^2-2,r^2+2\) the first entry has residues \(-8,-4,-4\),
nonsquares in \(\Q,\Q(\sqrt2),\Q(\sqrt{-2})\), respectively.
The quaternion residues force \(e=f=g=0\). At \(D_*\) they require
\((-1)^i a\) square in \(\Q(2^{1/4})\). Its only quadratic subfield
is \(\Q(\sqrt2)\), since two distinct ones would make it a Galois
extension. Thus \(d\) is one of \(1,2,-D_*,-2D_*\) modulo squares.

Specialize at \(r=2\). If \(b\) is an integral compact cocycle and
\(c\) is complex conjugation, then \((1+c)b(c)=0\) in \(T_2E(1)\).
Untwisting gives a real invariant vector of \(T_2E\).
Its reduction is a double of a real four-torsion point, so it lies in
the identity component of \(E(\R)\). At \(k=12\) the largest real
root of the cubic is zero, hence the two-torsion in that component
is \(\{O,P\}\). The projected character is trivial at \(c\), ruling
out both negative choices since \(D_*(2)=8\). Lemma~\ref{lem:opposite}
at the same parameter rules out \(1\). This proves the formula.
\end{proof}

\end{document}